\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.93in,top=0.91in,bottom=0.87in,headheight=15pt]{geometry}
\ifdefined\XeTeXversion\else\usepackage[T1]{fontenc}\usepackage{lmodern}\fi
\usepackage{amsmath,amssymb,xcolor}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent]{hyperref}
\definecolor{accent}{HTML}{155B60}
\definecolor{ink}{HTML}{192D3E}
\ifdefined\XeTeXversion
\DeclareFontFamily{TU}{notes}{}
\DeclareFontShape{TU}{notes}{m}{n}{<->"[lmroman10-regular.otf]:mapping=tex-text;"}{}
\DeclareFontShape{TU}{notes}{m}{it}{<->"[lmroman10-italic.otf]:mapping=tex-text;"}{}
\DeclareFontShape{TU}{notes}{b}{n}{<->"[lmroman10-bold.otf]:mapping=tex-text;"}{}
\DeclareFontShape{TU}{notes}{bx}{n}{<->ssub*notes/b/n}{}

\DeclareFontShape{TU}{notes}{m}{sl}{<->ssub*notes/m/it}{}
\fi
\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{12pt plus 2pt}{4pt}{\Large\color{ink}\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{8pt plus 1pt}{3pt}{\large\color{accent}\bfseries}}
\makeatother
\DeclareMathSizes{10}{10}{8}{8}
\hypersetup{pdftitle={Green inverses and the full regularized zeta value for networks of shrinking slits}}
\begin{document}\interdisplaylinepenalty=9750
{\color{ink}\LARGE\bfseries Green inverses and the full regularized zeta value\\for networks of shrinking slits\par}\medskip

{\small Michael Haislip --- project initiator and coordinator\\
No human mathematical authorship claimed\\
Project contact: \href{mailto:michael.haislip.research@gmail.com}{michael.haislip.research@gmail.com}\\
31 December 2026\par}

\section*{Abstract}

Joining nearly disconnected surfaces produces small positive eigenvalues whose reciprocals can grow at unrelated rates. We approximate the centered inverse of the Friedrichs Laplacian on a network of sewn Euclidean cone surfaces by a block operator on the original sheets. A finite matrix gives an asymptotic formula for the full finite part of the spectral zeta function at one. Both errors are absolute and bounded by a constant times a positive power of the largest hull diameter. The constants are uniform for fixed sheets and a fixed graph, a bounded number of slits in each matching collinear group, and attachment points whose distances are at least a fixed multiple of a fixed positive power, less than one, of the hull diameters. Replacing a matching group of collinear cuts by one segment of four times its logarithmic capacity preserves this finite part and every ordered positive reciprocal eigenvalue to the same accuracy, even when the genus changes. The proof matches fluxes exactly on each original sheet before estimating the residual. This prevents a very weak connection from amplifying the error. We also obtain a contour formula for the finite part with the actual small positive eigenvalues removed. The proof is conventional. It has not been checked by an independent human referee or a proof assistant, and no historical priority is claimed.

\textbf{Keywords:} spectral zeta function; Friedrichs Laplacian; Euclidean cone surfaces; Green function; logarithmic capacity; singular perturbation; small eigenvalues.\\
\textbf{MSC 2020:} 58J50 (primary); 58J52, 58J37, 35J08, 31A15 (secondary).

\section*{1. What survives capacity replacement?}

A small error in a positive eigenvalue $\lambda$ can become a large error in $1/\lambda$. This matters for the finite part at one because it counts every positive reciprocal, including those of the modes that separate the nearly disconnected pieces. Stabilizing the inverse by sheet averages gives a uniform auxiliary problem. Recovering the original inverse with absolute accuracy requires identifying which residuals can excite the large sheet constants.

Let the vertices of a fixed finite connected multigraph with edge set $\mathrm{E}\ne\emptyset$ carry connected closed orientable Euclidean cone surfaces $X_v$ of areas $a_v$. Write $n$ for the vertex count. Use the nonnegative Friedrichs Laplacian $\Delta=-\operatorname{div}\nabla$ and set

\begin{equation*}
Z(X)=\lim_{s\to1}\left(\sum_{\lambda>0}\lambda^{-s}-\frac{|X|}{4\pi(s-1)}\right)
\end{equation*}
by continuation, counting multiplicity. For the disjoint union $X_0$ take sums. Kokotov and Korikov \cite[Theorem 1.4 and \S4]{KokotovKorikov2026} treat a single separating slit. Here the positions of different attachments can approach one another, and an attachment may itself consist of several slits.

Each edge $e$ has two marked ports $p_e^\pm$ on the incident sheets, with distinct labels giving distinct points on a common sheet. They lie in fixed compact subsets of the regular parts in oriented Euclidean isometric coordinates centered at the ports. The charts need only be individually embedded with uniform radius. At both ports cut along the same set $E_e$ of at most $m_0$ disjoint closed intervals of positive lengths with convex hull $[0,h_e]$. Sew each upper bank to the opposite lower bank and conversely by equal coordinates. Slit tips have angle $4\pi$. The surface $X_h$ is connected. Identify its $L^2$ space with that of $X_0$ by restriction away from the cuts. Let $\Delta_h,\Delta_0$ denote the corresponding Laplacians and use primes for the replacement family. Write $v_e^\pm$ for the sheets carrying $p_e^\pm$. The hull starts at zero, which is always a tip.

\begin{figure}[ht]\centering\setlength{\unitlength}{1mm}\small
\begin{picture}(142,43)(0,-8)
\put(0,0){\line(1,0){52}}\qbezier(0,0)(5,6)(10,12)\qbezier(52,0)(57,6)(62,12)\put(10,12){\line(1,0){52}}
\put(0,22){\line(1,0){52}}\qbezier(0,22)(5,28)(10,34)\qbezier(52,22)(57,28)(62,34)\put(10,34){\line(1,0){52}}
\qbezier(18,6)(22,7.6)(26,6)\qbezier(18,6)(22,4.4)(26,6)
\qbezier(18,28)(22,29.6)(26,28)\qbezier(18,28)(22,26.4)(26,28)
\multiput(18,7.5)(0,2){10}{\line(0,1){1}}
\multiput(26,7.5)(0,2){10}{\line(0,1){1}}
\qbezier(36,6)(40,7.6)(44,6)\qbezier(36,6)(40,4.4)(44,6)
\qbezier(36,28)(40,29.6)(44,28)\qbezier(36,28)(40,26.4)(44,28)
\multiput(36,7.5)(0,2){10}{\line(0,1){1}}
\multiput(44,7.5)(0,2){10}{\line(0,1){1}}
\put(18,6){\makebox(0,0){$\bullet$}}
\put(16.5,6){\makebox(0,0)[r]{$p_e^-$}}
\put(18,28){\makebox(0,0){$\bullet$}}
\put(16.5,28){\makebox(0,0)[r]{$p_e^+$}}
\put(18,-3){\line(1,0){26}}\put(18,-3.8){\line(0,1){1.6}}\put(44,-3.8){\line(0,1){1.6}}
\put(80,0){\line(1,0){52}}\qbezier(80,0)(85,6)(90,12)\qbezier(132,0)(137,6)(142,12)\put(90,12){\line(1,0){52}}
\put(80,22){\line(1,0){52}}\qbezier(80,22)(85,28)(90,34)\qbezier(132,22)(137,28)(142,34)\put(90,34){\line(1,0){52}}
\qbezier(98,6)(110,7.6)(122,6)\qbezier(98,6)(110,4.4)(122,6)
\qbezier(98,28)(110,29.6)(122,28)\qbezier(98,28)(110,26.4)(122,28)
\multiput(98,7.5)(0,2){10}{\line(0,1){1}}
\multiput(122,7.5)(0,2){10}{\line(0,1){1}}
\put(98,6){\makebox(0,0){$\bullet$}}
\put(96.5,6){\makebox(0,0)[r]{$p_e^-$}}
\put(98,28){\makebox(0,0){$\bullet$}}
\put(96.5,28){\makebox(0,0)[r]{$p_e^+$}}
\put(98,-3){\line(1,0){24}}\put(98,-3.8){\line(0,1){1.6}}\put(122,-3.8){\line(0,1){1.6}}
\put(31,-4.5){\makebox(0,0)[t]{$h_e$}}
\put(110,-4.5){\makebox(0,0)[t]{$\ell_e=4\operatorname{cap}(E_e)$}}
\put(71,17){\makebox(0,0){$\longrightarrow$}}
\end{picture}
\caption{One edge of the network before and after capacity replacement (schematic). The same collinear set $E_e$ is cut at both ports, and each upper bank is sewn to the opposite lower bank. The broken lines join slit tips that are identified. The two slits on the left are replaced by one segment with the same logarithmic capacity and the same anchored tip. Here the replacement lowers the genus by one.}
\end{figure}

Write $h=\max_e h_e\to0$, suppressing the other configuration data in $X_h$. For any two distinct port labels $i,j$ on the same sheet belonging to $e,f$, including the two ends of a loop when $e=f$, impose

\begin{equation*}
d(p_i,p_j)\ge b\max(h_e,h_f)^\alpha,\qquad b>0,\qquad 0<\alpha<1. \tag{1}
\end{equation*}
The constants and $m_0$ are fixed. Within each $E_e$ there is no lower bound on ratios of lengths or on positive gaps. Put $\kappa=(1-\alpha)/4$, $\ell_e=4\,\operatorname{cap}(E_e)$ with logarithmic capacity normalized to $1/4$ for a unit segment. Write $\lambda_j$ in increasing order starting with $\lambda_0=0$.

Write $G_h=\Delta_h^\dagger$ for the inverse off the common global constant, extended by zero on that constant. Use $\|\cdot\|_{\rm HS}$ on the common area space. For sufficiently small hulls both surgeries are defined in disjoint disks.

\vskip 4pt{\color{ink}\textbf{Theorem 1 (absolute replacement).} At every edge replace $E_e$ by the anchored segment $[0,\ell_e]$ at the same pair of ports. Both families have one zero and exactly $n-1$ positive eigenvalues tending to zero, with a uniform gap above these $n$ modes. Uniformly under (1),}

\begin{equation*}
\begin{aligned}
\|G_h-G'_h\|_{\rm HS}+|Z(X_h)-Z(X'_h)|
&+\sup_{j\ge1}\left|\lambda_j(X_h)^{-1}-\lambda_j(X'_h)^{-1}\right|\\
&\le C h^\kappa .
\end{aligned}\tag{2}
\end{equation*}
The constant may depend on the fixed surfaces, graph, compact regular sets, $b,\alpha,m_0$. In particular there is no comparability hypothesis on capacities, lengths or internal gaps. The estimate compares ordered spectra with multiplicity, without a choice of basis for a small cluster. Both finite parts can diverge. All error bounds in the three theorems are additive. For the full finite parts no reciprocals have been deleted. The exponent comes from the matching annuli and the finite Sobolev exponent in \S4. It is not intended as a sharp rate.

The same error holds for the difference of shifted inverses in Hilbert--Schmidt norm, since the map $D\mapsto I-(I+D)^{-1}$ on the centered space sends $G_h$ to $(\Delta_h+I)^{-1}$ there and the global constant blocks agree. Conversely a shifted estimate alone would lose a factor of order $\lambda^{-2}$ on inversion near zero. Deleting the first $n-1$ positive reciprocals in each finite part also preserves the comparison by (2).

\textbf{More generally}, (2) holds for any two configurations with the same ports, charts, graph and capacity on each edge. Require both slit sets at edge $e$ to lie in $[0,h_e]$, to have a tip at zero and to obey the same interval bound. Impose (1) with these common upper bounds $h_e$ and use $h=\max_e h_e$ in (2). Equal capacity alone does not control hull diameter.

The anchored endpoint at zero remains a tip in every comparison. In particular the regular disk argument of (9) can use the old upper bounds even if the replacement length is much smaller. The tip at zero keeps the same center for the covering estimates in \S4.

\subsection*{Two slits and a change of topology}

For $E=[0,u]\cup[d,d+u]$, $d>u$, the polynomial $Q(z)=z(z-d-u)$ has $Q^{-1}([-du,0])=E$. The Green function at infinity is $\frac12 g_{[-du,0]}(Q(z))$, with $g$ normalized as in \S3, by its boundary values and pole. Hence

\begin{equation*}
\operatorname{cap}(E)=\sqrt{du}/2,\qquad \ell=2\sqrt{du}. \tag{3}
\end{equation*}
At contact $d=u$ the merged segment gives the same value. For $d=u^\gamma$, $0<\gamma<1$, the effective logarithm is $\frac{1+\gamma}{2}\log(1/u)+\log 2$. Even $d/u\to1$ with arbitrarily small positive gaps is allowed. The error in (2) here is measured in the hull diameter $d+u$. A second slit contributes two further $4\pi$ tips, and thus raises the genus by one relative to the replacement by Gauss--Bonnet.

The segment in this example is anchored at zero. Equal capacities fix the far constant, but they need not fix the dipole. For the symmetric pair the equilibrium centroid is $(d+u)/2$, whereas for the replacement it is $\sqrt{du}$. A claim about the next geometric term would have to address that difference.

\section*{2. A finite matrix for the full inverse}

In estimates $C$ denotes a generic positive constant which can change at each occurrence. All operator errors below are absolute. Take the real Hilbert space of sheet values $V=\mathbb R^n$ with inner product $\sum_v a_v c_v d_v$. Use complexification for spectral parameters. Write $U$ for isometric inclusion as piecewise constants, $P=UU^*$, $H=\ker P$. Put $(Bc)_e=c_{v_e^+}-c_{v_e^-}$ with the edge space Euclidean. Let $G$ be the direct sum of centered Green inverses, zero on $P L^2$, with kernels zero across different sheets. Define

\begin{equation*}
W_e(x)=G(x,p_e^+)-G(x,p_e^-),\qquad
M_{ef}=\sum_{\sigma,\tau=\pm1}\sigma\tau\,G(p_e^\sigma,p_f^\tau).
\end{equation*}
Use the Robin value $m(p)=\lim_{x\to p}[G(x,p)+(2\pi)^{-1}\log d(x,p)]$ for a repeated point. Let $W$ have columns $W_e$. They are uniformly bounded in $L^2$ by the fixed local logarithmic singularity and smooth regular remainder. Indeed subtract a translated log with a fixed cutoff and apply the fixed centered inverse to the resulting bounded source. This also gives $L^2$ continuity in the port.

Set

\begin{equation*}
L_e=\log(4/h_e),\quad L=\min_e L_e,\quad D_e=\pi^{-1}\log(1/\operatorname{cap}(E_e)),\quad
R=\operatorname{diag}(D_e)+M,\quad Y=UB^*+W .
\end{equation*}
\subsection*{Sheet potentials, edge currents and cycles}

Let $\Pi$ be the orthogonal projection onto the global constants. On $V_c=\{c\in V:\sum_v a_v c_v=0\}$ write $U_c=U|_{V_c}$ and $B_c=B|_{V_c}$. The adjoints use the area inner product on $V$. In particular $(B^*j)_v$ is the signed sum of incident currents divided by $a_v$, and takes values in $V_c$. The Laplacian models below use $(I-\Pi)L^2=U_c V_c\oplus H$. Work in a fixed length unit. Changes of unit cancel between the capacity logarithm and the two Robin self-values of an edge.

For $h$ small the edge matrix $R$ is positive by \S4. Connectivity makes $B_c$ injective. Define

\begin{equation*}
S=(B_c^*R^{-1}B_c)^{-1},\qquad F=R^{-1}B_c S,\qquad
\mathrm C=R^{-1}-FS^{-1}F^* .
\end{equation*}
The inverse defining $S$ is taken only on $V_c$. If an orientation is reversed, conjugate the edge coordinates by the corresponding sign. The vertex matrices use an area-orthonormal basis of $V_c$. For $n=1$ omit all empty blocks and set $\mathrm C=R^{-1}$. For a centered sheet forcing $f$, $j=Ff$ has divergence $B^*j=f$ and minimizes $j^*Rj$ at that divergence, since $Rj=B_c Sf$ is orthogonal to every circulation. The operator $\mathrm C$ inverts the compression of $R$ to $\ker B^*$ and vanishes on the orthogonal complement, by $B^*\mathrm C=0$ and by testing $R\mathrm C$ against that kernel. Thus $\mathrm C$ is positive semidefinite and vanishes on a tree.

\vskip 4pt{\color{ink}\textbf{Theorem 2 (network law).} On $U_cV_c\oplus H$, with zero extension on the global constant, the following approximation holds under the hypotheses of \S1.}

\begin{equation*}
G_h=
\begin{pmatrix}
S&-F^* W^*\\
-WF&G-W\mathrm C W^*
\end{pmatrix}
+O_{\mathrm{HS}}(h^\kappa). \tag{A}
\end{equation*}
For the full finite part one has separately

\begin{equation*}
Z(X_h)-\sum_v Z(X_v)=
\operatorname{tr}_{V_c} S-\operatorname{tr}(W\mathrm C W^*)+O(h^\kappa). \tag{B}
\end{equation*}
Here $O_{\rm HS}$ measures an error in the Hilbert--Schmidt norm of operators on the common area space. The traces in (B) are ordinary finite-dimensional traces, with $\operatorname{tr}(W\mathrm C W^*)=\operatorname{tr}(\mathrm C W^*W)$. Neither estimate involves a power of $\|S\|$ multiplying the error. Formula (B) requires control of a regular diagonal in addition to (A). For a tree only the sheet-potential trace remains. A cycle can give a further negative correction. For a loop on a single sheet the change is $-\|W_e\|^2/R_{ee}+O(h^\kappa)$ when it is the only edge.

\textbf{An extreme scale test.} Take two intervals of length $\exp(-h^{-2})$ at opposite ends of $[0,h]$. Equation (3) makes $D_e$ of order $h^{-2}$. On one separating bridge the main term in (B) then has that order. In particular (2) compares all positive reciprocals to absolute accuracy even though the first reciprocal diverges at this rate. The estimate bounds the absolute discrepancy even here. A leading reduced correction of order $h^2$ would be below the accuracy of this estimate.

\subsection*{After removing the true small spectrum}

Write $Z_{\rm red}(X)=Z(X)-\sum_{j=1}^{n-1}\lambda_j(X)^{-1}$ and choose a fixed circle radius $\rho$ less than half the first positive eigenvalue of $X_0$. Define

\begin{equation*}
\Phi(z)=R-z^{-1}BB^*+zW^*(I-zG)^{-1}W .
\end{equation*}
\vskip 4pt{\color{ink}\textbf{Theorem 3 (reduced trace).} Constants in the contour estimates may depend on $\rho$. A prime on $\Phi$ denotes differentiation in $z$. On the positively oriented circle $|z|=\rho$, $\Phi$ is invertible for small $h$. One has}

\begin{equation*}
Z_{\rm red}(X_h)-\sum_v Z(X_v)
=-\frac{1}{2\pi i}\oint_{|z|=\rho}
\operatorname{tr}\big(\Phi(z)^{-1}\Phi'(z)\big)\frac{dz}{z}+O(h^\kappa). \tag{4}
\end{equation*}
In particular, with $t=\operatorname{tr}(WR^{-1}W^*)$,

\begin{equation*}
Z_{\rm red}(X_h)-\sum_v Z(X_v)
=-t-\operatorname{tr}(R^{-1}BB^*R^{-1}W^*GW)
+O(t/L^2+h^\kappa). \tag{5}
\end{equation*}
There is no assumption comparing the largest and smallest logarithms. With separated fixed ports and single slits the leading correction is $-\pi\sum_e\|W_e\|^2/L_e+O(L^{-2})$. With moving ports $M$ can have off-diagonal entries of order $L$, and replacing $R$ by its diagonal can fail at first order. The power remainder need not be small relative to $t$ in every geometry. In particular a contribution with $L_f\gg L^2$ can disappear inside the stated $O(L^{-2})$ remainder of that fixed-port expansion. Use (4) to keep the full matrix dependence.

For two sheets and one edge let $\mu=a_+a_-/(a_++a_-)$, $I_e=\|W_e\|^2$, $m_\pm=m(p_e^\pm)$. Then $BB^*=1/\mu$, $R=D_e+m_++m_-$, and (5) becomes

\begin{equation*}
Z_{\rm red}-Z(X_+)-Z(X_-)=-I_e/R-\langle W_e,GW_e\rangle/(\mu R^2)+O(L^{-3}).
\end{equation*}
For (3) at fixed ports with $d=u^\gamma$, the leading term is $-2\pi I_e/((1+\gamma)\log(1/u))$. When there is just one sheet, $B=0$ and (4) gives $-t+O(h^\kappa)$ by evaluation at zero. A loop with distinct fixed ports on that sheet therefore detects the squared $L^2$ distance between the two Green columns.

The bounds are additive. A leading reduced term is resolved when $h^\kappa=o(t)$. For fixed distinct ports a sufficient condition is $\max_e D_e=o(h^{-\kappa})$, since $W$ then has nonzero columns and $R\le C_0(1+\max_e D_e)I$. Moving ports can shrink a loop column, so the condition on $t$ is the more general test. A second term is resolved only when the total remainder is smaller than it.

\subsection*{Relation to earlier results}

Kokotov and Korikov \cite[Theorems 1.2 and 1.4 and (1.10)--(1.12)]{KokotovKorikov2026} supply the Steiner formula and the one-separating-slit normalization. Their \S4 matching already suggests further terms in the scalar bridge equation. The graph description of small eigenvalues has a classical hyperbolic precedent in Burger \cite{Burger1990}. A finite-rank resolvent update and its log derivative are familiar from point extensions \cite[\S2]{AissiouHillairetKokotov2012}.

There is substantial prior work on the effective length. Ward, Henshaw and Keller \cite[pp. 803, 806--808]{WardHenshawKeller1993} use logarithmic capacity to sum the logarithmic corrections for small planar holes. Paquin-Lefebvre, Iyaniwura and Ward \cite[Principal Result 1 and (2.3)--(2.4)]{PaquinLefebvreIyaniwuraWard2022} treat a trap cluster through its collective capacity. See also \cite{IyaniwuraWard2021} on passage times. The rank-one outer correction in Maz'ya and Movchan \cite[\S3 and preprint (89)]{MazyaMovchan2007} is a close kernel analogue for a scaled Dirichlet hole. Their uniformity in the two observation variables for a reference inclusion does not itself provide uniformity as rescaled gaps vanish. The factor $1/(1+\gamma)$ in the two-cut example has precedents in the two-hole matrix \cite[preprint pp. 16--17]{BonnaillieNoelDambrineLacave2016} and the converging-window resonance coefficient \cite[Theorem 1]{TrifanovaBagmutovKatasonovPopov2023}. For \cite{TrifanovaBagmutovKatasonovPopov2023} the observable is a resonance near a threshold for strips with Neumann walls. Here (2) concerns a compact network and includes every positive reciprocal. The cluster length, the two-cut coefficient and the log derivative by themselves are not claims of priority.

\textbf{A common sector.} For two identical sheets and matching cuts at identical positions, decompose the energy form by interchange of sheets. The sum extends through the cuts. The difference has opposite traces on the two banks. If reflection in the cutting line extends to an isometry fixing the cuts pointwise, the reflection-even difference has zero trace there and is the even Dirichlet-removal problem. On the upper half disk the reflection-odd difference instead has zero trace on the complementary diameter and a free trace on the windows. The natural condition there is Neumann. Points have zero form capacity in dimension two, so no extra endpoint condition enters this splitting. Without global symmetries the calculation applies locally in the matching disks. Compare the capacity and sign-jump results in \cite{AbatangeloFelliHillairetLena2019,FelliNorisOgnibeneSiclari2025}, the planar obstacle expansion \cite{ChristiansenDatchev2023} and the half-flux transmission and symmetric examples in \cite[(2.7), \S3.2]{ChristiansenDatchevYang2025}.

The objective here is an absolute network estimate for the original centered inverse and for its finite part on compact sewn surfaces. The proof must handle both transmission channels and separately integrate the regular diagonal. Sections 3--4 control the projected inverse, \S5 balances sheet forces before restoring constants, \S6 proves the full law and replacement, and \S7 computes the reduced law by a fixed contour.

\section*{3. Harmonic matching in the double disk}

Let $E=\bigcup_{j=1}^k[a_j,b_j]$ in increasing order, with hull $[0,s]$. On the plane cut along $E$ put

\begin{equation*}
\mathcal S(z)=\prod_j\sqrt{(z-a_j)(z-b_j)}
\end{equation*}
with each factor asymptotic to $z$. There is a unique real monic polynomial $\mathcal P$ of degree $k-1$ such that the integral of $\mathcal P/\mathcal S$ over each bounded open gap vanishes. A nonzero homogeneous solution of degree at most $k-2$ would need a root in each gap since $\mathcal S$ is real of fixed sign there. This proves invertibility, and $\mathcal P$ itself has one simple zero in each gap. For $k=1$ use $\mathcal P=1$.

The upper boundary value of $\mathcal P/\mathcal S$ on the cuts is $-i|\mathcal P|/|\mathcal S|$, since the real signs alternate. Collapsing the Cauchy contour onto the cuts gives

\begin{equation*}
\mathcal P(z)/\mathcal S(z)=\int_E\frac{d\nu(t)}{z-t},\qquad d\nu(t)=\frac{|\mathcal P(t)|}{\pi |\mathcal S(t)|}\,dt .
\end{equation*}
Endpoint arcs vanish by the inverse square root bound, and the coefficient at infinity gives mass one. The potential $\int\log|z-t|\,d\nu(t)$ is continuous by local integrability against the inverse square root densities, constant along each interval by the tangential derivative of a local primitive, and takes the same constant on all intervals by the gap conditions. Denote this constant by $\log\operatorname{cap}(E)$, equivalently the negative of the constant term of the Green function at infinity. Then

\begin{equation*}
g_E(z)=\int\log|z-t|\,d\nu(t)-\log\operatorname{cap}(E)
\end{equation*}
is nonnegative by the minimum principle and vanishes on $E$. For a single interval the primitive of $1/\sqrt{z(z-s)}$ gives $\log|(2z-s+2\sqrt{z(z-s)})/s|$, hence capacity $s/4$. Comparing the two Green functions for $E\subset[0,s]$ on the complement of $[0,s]$ gives $\operatorname{cap}(E)\le s/4$ by the minimum principle including the removable difference at infinity. Consequently $D_e\ge L_e/\pi$.

For $|z|\ge2s$ the potential gives

\begin{equation*}
g_E(z)=\log|z|-\log\operatorname{cap}(E)+O(s/|z|),\qquad
|\nabla(g_E-\log|z|)|\le C s/|z|^2. \tag{6}
\end{equation*}
The constants use just the support and unit mass. Although endpoint coefficients may grow without bound, on cross-sewn copies $+g_E$ and $-g_E$ form one weakly harmonic function. Their zero bank values agree and derivatives match by reflection symmetry and the sign change. At each endpoint $a$ the coordinate $z=a+\xi^2$ removes the square root singularity of the primitive. The local Dirichlet energy is finite and there is no point source. A harmonic function built this way is bounded on the entire sewn double disk by its outer boundary maximum in absolute value.

\section*{4. The inverse with sheet averages controlled}

Write $A=(\Delta_h+P)^{-1}$ on the entire area space and $A_0=P+G$. The positive form $\mathcal E(u)+\|Pu\|_2^2$ has trivial nullspace by connectivity and discrete spectrum for each configuration. Uniform coercivity follows below. The bounded projection measures sheet averages as $L^2$ data. It need not preserve the energy domain. We use $I$ for the identity operator. For kernels with standard local singularity let $\mathcal D$ denote the integral of the Robin diagonal with the same log subtraction as for $G$. Use the ordinary integrated diagonal for differences where the singularities cancel. In explicit terms $m_D(y)=\lim_{x\to y}[D(x,y)+(2\pi)^{-1}\log d(x,y)]$ and $\mathcal D(D)=\int m_D(y)\,dS_y$. All pointwise statements concern regular points away from cuts up to null sets.

\vskip 4pt{\color{ink}\textbf{Lemma 4.1 (projected inverse).} For $N=R+BB^*$ and $\widehat A=A_0-YN^{-1}Y^*$,}

\begin{equation*}
\|A-\widehat A\|_{\rm HS}+
|\mathcal D(A)-\mathcal D(\widehat A)|\le C h^\kappa . \tag{7}
\end{equation*}
\subsection*{Green energy and row scales}

\textbf{Matrix bounds.} On each original sheet take uniform probability measures on circles of radii $\delta_i=c h_e^\alpha$ at the ports, with $0<c<b/4$ fixed making doubled disks disjoint by (1). Their Green energy matrix is nonnegative by the centered inverse (the fixed-circle trace theorem puts each measure in the dual energy space). Each off-diagonal entry differs from the point value by $O(1)$ uniformly, by the circle mean property for the logarithm and smoothness of its regular part. The self-energy is $m(p_i)+(2\pi)^{-1}\log(1/\delta_i)+O(1)$ by scaling. Passing to signed differences at the two ends yields

\begin{equation*}
M+\operatorname{diag}(\alpha L_e/\pi)\ge -C I .
\end{equation*}
Put $\Lambda=\operatorname{diag}(1+D_e)$. Thus $N\ge R\ge c_1\Lambda$ for small $h$. Also $|M_{ef}|\le C\min(L_e,L_f)$ directly from (1) and the fixed logarithmic singularity, including loops. The entries of $\Lambda^{-1}N$ are bounded and its determinant is bounded below by $c_1^{|\mathrm{E}|}$ by similarity to a positive matrix. The adjugate formula gives a uniform bound on $(\Lambda^{-1}N)^{-1}$.

The cutoff construction of the fixed kernels in \S2 also gives the gradient bound needed below. In the fixed regular chart variable subtract the translated log from the column, with a cutoff in that chart. The remaining bounded sources, and their derivatives in the pole parameter, have uniform fixed-sheet centered inverse bounds by Sobolev duality. Evaluating that solution, including when the observation point approaches an old cone, is bounded by the fixed-sheet elliptic estimate for bounded data. One can see the latter directly in a cone chart by pulling the bounded source back to the disk: the area weight there is a constant times $|z|^{2b_0-2}$ for some $b_0>0$, in $L^s$ for some $s>1$. Subtract a bounded disk potential and bound the harmonic remainder on the inner disk from an outer annulus. Symmetry now controls the regular-variable derivative even with a pole near an old cone.

\subsection*{Sheet deviations and coercivity}

For every fixed $2\le q<\infty$ the form domain on the sewn surface satisfies

\begin{equation*}
\begin{aligned}
\|(I-P)u\|_q+\|(I-P)u\|_2 &\le C_q\sqrt{\mathcal E(u)},\\
\|u\|_q+\|u\|_2 &\le C_q(\sqrt{\mathcal E(u)}+\|Pu\|_2).
\end{aligned}\tag{8}
\end{equation*}
\textbf{Filling the exterior.} On each original sheet extend into each disk of radius $2h_e$ from the annulus of radii $2h_e,4h_e$. Subtract its annular mean, rescale a fixed bounded annular extension, and restore the mean. The cost in squared gradient is at most a constant times that annular energy by scaled Poincar\'e. All disks of radii $4h_e$ are disjoint for small $h$. On the filled sheet the fixed Sobolev and Poincar\'e estimates control deviation from its filled mean in $L^q$ and $L^2$ by the square root of the energy. Fixed original cones can be covered by finitely many sectors.

\textbf{Recovering the actual half disks.} Let $\bar u$ be the filled sheet mean. On an open half disk $K$ of radius $4h_e$ along the cutting line let $m_J$ be the original mean on its half annulus $J$ of radii $2h_e,4h_e$. These open halves do not cross a bank. Scaled Poincar\'e and H\"older give

\begin{equation*}
\|u-m_J\|_{L^q(K)}\le C_q h_e^{2/q}\|\nabla u\|_{L^2(K)},\qquad
|K|^{1/q}|m_J-\bar u|\le (|K|/|J|)^{1/q}\|u-\bar u\|_{L^q(J)} .
\end{equation*}
The second norm was bounded on the exterior. The same comparison holds at exponent two. Adding over this fixed number of half disks controls the original functions relative to the filled averages. Replacing those constants by the true sheet averages costs at most a factor two by H\"older. This proves the first line of (8). Adding back the averages proves the second. No extension through any internal gap enters. The letters $p,q$ will denote exponents only, with subscripts on column vectors such as $q_y$. The first line is a norm estimate on deviations of a form function, even if the deviations themselves jump across cuts.

Testing the stabilized equation against its solution now gives $A:L^p\to L^q\cap L^2$ uniformly when $p=q/(q-1)$. We use a single dual pair from here on.

\subsection*{Source estimates and the omitted disks}

\textbf{Columns near tips.} Choose

\begin{equation*}
\beta=(1+\alpha)/2,\qquad \theta=(1-\alpha)/(2(1+\alpha)),\qquad
q=2/\theta,\qquad p=q/(q-1),\qquad r_e=h_e^\beta .
\end{equation*}
For a regular $y$ use a flat disk of radius $d$ equal to a small fixed multiple of the distance in the original sheet to the nearest tip or old cone, capped at a fixed small scale. Such a disk exists uniformly on the sewn surface. Take both coordinate disks of radius $5h_e$ and project their sewn union to the common disk. This map is a double cover branched only at the tips. If $y$ lies within $2h_e$ of the port, its small disk projects inside that larger disk and lifts trivially since it misses every branch point. Outside these neighborhoods the radius chosen avoids the cuts since a tip is at the port. Fixed cone angles only affect the constant. With no tips or cones on a sheet use the cap.

Use a scaled smooth cutoff equal to one near the center on $(2\pi)^{-1}\log(d/|x-y|)$ inside that flat disk, obtaining $\xi_y$ with $\Delta_h \xi_y=\delta_y+f_y$, $\|f_y\|_p=O(d^{-\theta})$ by scaling. The projection $P\xi_y$ is bounded. Subtracting $\xi_y$ and applying (8) gives

\begin{equation*}
\|A(\cdot,y)\|_2+\|A(\cdot,y)\|_q\le C d^{-\theta},\qquad
|m_A(y)|\le C(1+|\log d|+d^{-2\theta}). \tag{9}
\end{equation*}
\textbf{Evaluation at the pole.} More precisely $A(\cdot,y)=\xi_y-A(f_y+P\xi_y)$. The individual pole is outside the energy space. Pair the cutoff distribution with $A\psi$ for smooth data $\psi$, using approximation on its supporting chart. Local elliptic regularity applies to $\Delta_h A\psi=\psi-PA\psi$, including across a bank with a bounded piecewise constant term. This gives the kernel representation by symmetry. The regular remainder is continuous locally because its source is locally in $L^p$, $p>1$, and two-dimensional interior $W^{2,p}$ embeds in continuous functions. For fixed geometry the same continuity of evaluating $Ab$ against $b\in L^p$ follows by (8) and the local equation, hence column pairing holds by density. Pairing with $-f_y-P\xi_y$, whose $L^p$ cost is $O(d^{-\theta})$, yields the diagonal bound in (9), including the cutoff constant $(2\pi)^{-1}\log d$.

For $y$ within $4r_e$ of a port of edge $e$ we have $\int d^{-2\theta}=O(r_e^{2-2\theta})$ on that disk by summing inverse powers of distances to the bounded number of tips, regardless of gaps. The other ports are farther away by (1). The log term has integral $O(r_e^2(1+|\log r_e|))$. These bounds control the omitted contribution to squared column norms and absolute diagonal integrals. For $\widehat A$ use its bounded matrix coefficients and fixed kernels. Its column norm there is $O(1+L_e+\lvert\log\lvert y-p_i\rvert\rvert)$ for the nearby port $i$, and its Robin diagonal is bounded by a constant times the square of that expression, since logs from other ports are $O(L_e)$. The resulting omitted errors in (7) are $O(h^\kappa)$ because $\beta(1-\theta)>\kappa$.

\subsection*{Exterior columns and transmission}

Take $y$ outside the omitted disks and let $b_y$ be the vector representing evaluation at its sheet in $V$ (one entry $1/a_{v(y)}$). Put $g_y=W(y)^t$ in real coordinates and solve

\begin{equation*}
Nq_y=B b_y+g_y,\qquad c_y=b_y-B^*q_y,\qquad
k_y=G(\cdot,y)-Wq_y+Uc_y .
\end{equation*}
Thus $k_y$ is the column of $\widehat A$. Since $|(g_y)_e|\le C L_e$, the row-scaled bound on $N$ gives $|q_y|\le C$ and then the individual equations give $D_e |(q_y)_e|\le C L_e$. These estimates hold even if capacities are exponentially smaller than hulls. The source of $k_y$ on $X_0$ is $\delta_y-U b_y$ plus $UB^*q_y$ minus the signed port sources with coefficients $q_y$. Since $Pk_y=Uc_y$, the stabilized source away from the ports is exactly $\delta_y$.

At each end $\sigma=\pm1$ of $e$ in chart coordinate $\zeta$, write $q_e=(q_y)_e$ and let $s_e(y)$ be the distance on the original sheet of $y$ to the nearer of the two ports on that sheet, capped at a small constant (use the cap if neither is there). On $|\zeta|\le2r_e$,

\begin{gather*}
k_y=C_\sigma+\sigma q_e(2\pi)^{-1}\log|\zeta|+
O\big(|\zeta|(s_e(y)^{-1}+h_e^{-\alpha})\big),
\\ C_+-C_-=(Bc_y+g_y-Mq_y)_e=D_e q_e . \tag{10}
\end{gather*}
Here the constants refer to this edge. The derivative of the remainder is bounded by $C(s_e^{-1}+h_e^{-\alpha})$ by (1) and the regular local Green decomposition. Also $|C_\sigma|\le C L_e$. The minus sign on $Wq_y$ fixes both the source balance and the sign of the logarithm.

On the sewn pair use

\begin{equation*}
w_\sigma=(C_++C_-)/2+\sigma q_e(2\pi)^{-1}g_{E_e}(\zeta).
\end{equation*}
By (6) and (10) the discrepancy on $r_e<|\zeta|<2r_e$, including $r_e$ times its gradient, is at most

\begin{equation*}
C\left(r_e/s_e+r_e h_e^{-\alpha}+h_e/r_e\right).
\end{equation*}
The constant terms differ across the two ends by $-q_e\log(\operatorname{cap}(E_e))/\pi$, as required by (10). The boundary bound and the maximum principle give $|w|\le C L_e$ throughout the inner double disk.

Use $w$ inside $r_e$, $k_y$ outside $2r_e$, and a scaled smooth radial interpolation in between, calling the resulting column $a_y$. It has the original pole at $y$. On each transition the mismatch is the difference of two functions with bounded off-pole Laplacian in addition to the derivative terms. The cutoff derivatives are $O(r_e^{-1})$ and $O(r_e^{-2})$. The change in column $L^2$ costs $O(\sum_e r_e L_e)$ and that of its projection costs $O(\sum_e r_e^2 L_e)$ in sup norm by integration of the original log. In particular the sheetwise projection term has been controlled even in the interiors. The residual $b=(\Delta_h+P)a_y-\delta_y$ satisfies

\begin{align*}
\|b\|_p&\le C\sum_e\big[r_e^{2-\theta}+r_e^{1-\theta}(s_e^{-1}+h_e^{-\alpha})
+h_e r_e^{-1-\theta}+r_e^2 L_e\big]
\\ &\le C\sum_e\big[h_e^\kappa+r_e^{1-\theta}/s_e\big]. \tag{11}
\end{align*}
Indeed the interior source is bounded and derivatives of the cutoff cost the mismatch times $O(r_e^{-2})$ on area $O(r_e^2)$, with $2/p=2-\theta$. Both $\beta(1-\theta)-\alpha$ and $1-\beta(1+\theta)$ equal $\kappa$. The singularity at $y$ cancels upon subtracting the true column. All other local pieces have finite energy, and \S3 excludes tip sources. Thus $A(\cdot,y)=a_y-Ab$.

The subtracted column is the unique weak solution for these data by coercivity. By (8) the column error is at most $C\|b\|_p+O(\sum r_e L_e)$ in $L^2$. Since $\int s_e^{-2}=O(L_e)$ over allowed $y$, (11) has $L^2(dy)$ norm $O(h^\kappa)$, using $\beta(1-\theta)=\kappa+\alpha$. At $y$ the pole has been left intact, so the regular diagonal difference is bounded by $C d(y)^{-\theta}\|b\|_p$ by (9) and symmetry. The factor $d^{-\theta}$ has uniformly bounded $L^2$ norm by the bounded tip count. Cauchy--Schwarz now proves the integrated estimate. Adding the omitted disks proves (7). In particular the diagonal bound has been established separately from Hilbert--Schmidt convergence.

This proves the projected inverse lemma. The estimates up to this point apply with the original hull bounds even for the shorter replacement segment: (6) needs only support in $[0,h_e]$, (9) uses a tip at zero and the bounded tip count, and all matching disks are chosen with the old radii.

In particular $\|A-A_0\|_{\rm HS}=O(1/L)$ by (7), the fixed column bound for $Y$ and the lower estimate for $N$.

\section*{5. Restoring the sheet constants}

The hard part of using (7) is the upper left block of (A). On $V_c$ one would have to invert a matrix close to zero. Instead we construct approximate solutions for constant forcing and arrange for the remaining error to have exactly zero integral on every original sheet.

\subsection*{Uniform boundedness of the edge currents}

The equations for $f\in V_c$ are $q_f=Ff$, $c=Sf$, $B^*q_f=f$, $Rq_f=B_c c$. By the matrix bounds of \S4,

\begin{equation*}
R\ge c_0\Lambda,\qquad |R_{ij}|\le C_0\min(\Lambda_{ii},\Lambda_{jj}),\qquad
\Lambda_{ii}=1+D_i .
\end{equation*}
\textbf{Claim.} $\|F\|\le C$ independent of the ratio of any two diagonal scales.

Otherwise normalize a sequence so $|q_j|=1$, $\|f_j\|\to0$ and, along a subsequence, $q_j\to u$ for some unit vector $u\in\ker B^*$. Then $u^*R_j q_j=0$. But with $\delta=\min_{u_i\ne0}|u_i|>0$,

\begin{equation*}
c_0\sum_i \Lambda_{j,ii}|u_i|^2
\le u^*R_j u
=|u^*R_j(u-q_j)|
\le C\|u-q_j\|\delta^{-1}\sum_i \Lambda_{j,ii}|u_i|^2 .
\end{equation*}
This is impossible. The argument uses fixed finite edge dimension. It bounds edge flows while allowing arbitrarily large sheet potentials.

The bound uses only the two matrix constants and fixed finite graph data with the given weights. The lower bound on a nonzero coordinate is used only for the single limit vector after passage to a subsequence.

\subsection*{Matching the forcing without a pole}

For $f\in V_c$ with $\|f\|_V\le1$ form $k=U_c c-W q_f$ on the original sheets and write $j_e=(q_f)_e$. With $\sigma=+1,-1$ the two signs, one has in distributions on the original sheets

\begin{equation*}
\Delta_0 k=U_cf-\sum_{e,\sigma}\sigma j_e\,\delta_{p_e^\sigma}.
\end{equation*}
Indeed $\Delta_0 W_e$ equals the signed pair of port sources minus $UB^*$ applied to the coordinate vector of $e$. The exterior constants obey $C_+-C_-=(B_c c-Mq_f)_e=D_e j_e$. Match as in (10), with no source point $y$. Use the same radial cutoff from $r_e$ to $2r_e$. Call the patched function $a$. It has finite energy for each geometry and lies in the weak Friedrichs domain with square-integrable right hand side for each fixed configuration. Uniform bounds on the potentially huge $C_\sigma$ are unnecessary.

In either disk the exact difference between the inner model and the unpatched column is

\begin{equation*}
\frac{\sigma j_e}{2\pi}\left(\int\log|\zeta-t|\,d\nu_e(t)-\log|\zeta|\right)
+ O(|\zeta|h_e^{-\alpha}).                                      \tag{12}
\end{equation*}
The capacity constant cancels before any norm is taken. For the dual exponents $p,q$ and $\theta,\beta$ of \S4, the bracket has $L^q$ norm $O(h_e^\theta)$ on $|\zeta|\le2r_e$. On the disk of radius $2h_e$, scale by $h_e$, cancel the common log, and use Minkowski against the probability measure on $[0,1]$. Translated logs have uniformly bounded $L^q$ norms there. On the remaining annulus integrate $(Ch_e/|\zeta|)^q$ using $q>2$. The smooth term costs $O(r_e^{1+\theta}h_e^{-\alpha})$. Since $\theta>\kappa$ and $\beta(1+\theta)-\alpha=3\kappa$,

\begin{equation*}
\|a-k\|_q=O(h^\kappa).
\end{equation*}
A crude $r_e^\theta L_e$ bound would have an extra logarithm at this step.

Let $b=\Delta_h a-U_cf$. The calculation (11) now uses just the smooth exterior remainder, inner constant source and capacity tail. No projection term is present. Thus

\begin{equation*}
\|b\|_p\le C\sum_e \left(r_e^{2-\theta}+r_e^{1-\theta}h_e^{-\alpha}+h_e r_e^{-1-\theta}\right)=O(h^\kappa).
\end{equation*}
\textbf{Exact balance.} In the distribution on a single original, unsewn chart the positive Laplacian of $g_{E_e}$ is $-2\pi\nu_e$. Thus the distributional Laplacian of the restriction of $a$ to an original sheet is the ordinary off-cut source there minus $\sigma j_e\nu_e$ at every incident end, counting both ends of loops. The cutoff equals one near the whole slit set. Its derivatives have no seam contribution. This assertion follows also by applying the planar log distribution to (12). Testing on the closed original sheet against one yields

\begin{equation*}
\int_{X_v}(\Delta_h a)_{\rm off\ cuts}=\sum_{e,\sigma:v_e^\sigma=v}\sigma j_e
=a_v(B^*q_f)_v=a_v f_v .
\end{equation*}
There is no line source on the sewn surface. The terms in this calculation are the fluxes seen on the \emph{unsewn} sheets. In particular $Pb=0$ exactly, even when a port pair forms a loop. This step prevents a small residual from exciting a huge constant mode.

To check the flux sign directly, the potential $\log|\zeta-t|$ has outward radial derivative of total integral $2\pi$ on a circle containing $t$. The sign is reversed for the distribution of the nonnegative Laplacian. On a whole sheet the distribution tests to zero against one, so the ordinary, off-seam part has integral plus the sum of the signed fluxes. The balance is exact for each configuration before taking a limit.

\subsection*{The large block and its coupling to the sheets}

Use $X=U_c^*G_hU_c$ and $J=(I-P)G_h U_c$. The filling and half-disk proof of (8) gives the stronger deviation estimate

\begin{equation*}
\|(I-P)u\|_q+\|(I-P)u\|_2\le C\sqrt{\mathcal E(u)}
\end{equation*}
for $u$ in the sewn form domain. This follows before adding back the sheet averages. The function $(I-P)u$ itself may jump at the seams. Test the equation for $u=G_h b$ against $u$. Since $Pb=0$, $\mathcal E(u)=\langle b,(I-P)u\rangle$, whence $\|(I-P)G_h b\|_q\le C\|b\|_p$. For each fixed geometry $b$ is also in $L^2$.

Now $G_h U_cf=a-\Pi a-G_h b$. Applying $I-P$ gives $J=-WF+O(h^\kappa)$ from $V_c$ to $L^q$. In particular $J$ is uniformly bounded in this norm, since $W$ has uniform finite-$q$ log norms on the fixed sheets. Since $U_c^*\Pi=0$ and $Pb=0$,

\begin{equation*}
X f=S f+U_c^*(a-k)-J^*b=S f+O(h^\kappa).
\end{equation*}
Here $J^* b$ is evaluated by $L^q,L^p$ duality. These estimates are absolute even if $\|S\|$ is large.

To see why this step matters, consider a constant force on one component balanced by a sink on another. A small residual of nonzero sheet mean would mimic an additional flow across a bridge. The potential drop can then be of order that residual times a resistance much larger than $1/h^\kappa$. Exact balance is what permits the second application of duality.

\section*{6. Absolute inverse and finite part}

\subsection*{Unprojecting the inverse}

On the global orthogonal complement of constants the resolvent identity gives $A=G_h-G_h U_c(I+X)^{-1}U_c^*G_h$. Extend by the common constant block $A\Pi=\Pi$. Hence

\begin{equation*}
G_h=A-\Pi+G_h U_c(I+X)^{-1}U_c^*G_h.                         \tag{13}
\end{equation*}
The $H,H$ block is $A_{HH}+J(I+X)^{-1}J^*$. In that block (7) approximates $A_{HH}$ by $G-WN^{-1}W^*$. In this flow correction the norms $\|J\|$ and $\|WF\|$ are bounded. By \S5, $X-S=O(h^\kappa)$ and $J+WF=O(h^\kappa)$ in operator norm into their respective Hilbert spaces. Since $X,S\ge0$,

\begin{equation*}
\|(I+X)^{-1}-(I+S)^{-1}\|\le\|X-S\|.
\end{equation*}
All factors in the flow correction are bounded, and it has bounded rank. Its replacement by $WF(I+S)^{-1}F^*W^*$ thus costs $O_{\rm HS}(h^\kappa)$ even for unbounded $S$. On the finite spaces,

\begin{equation*}
N^{-1}=\mathrm C+F(I+S)^{-1}F^*,\qquad
B_c^*N^{-1}B_c=(I+S)^{-1}.
\end{equation*}
For instance $N=R+B_cB_c^*$, and multiplying the proposed expression for $N^{-1}$ by $N$ uses $B_c^*F=I$, $B^*\mathrm C=0$ and $RF=B_cS$. The lower block correction is therefore $-W\mathrm C W^*$ to within $O_{\rm HS}(h^\kappa)$. The two remaining blocks involving $X,J$ have bounded rank, so their operator errors suffice in Hilbert--Schmidt norm. This proves (A).

\subsection*{The finite part needs a separate argument}

For each original or sewn surface the compatible Euclidean cone metric is a flat Troyanov metric. A cone of angle $2\pi b_0$ has complex coordinate $z=r^{1/b_0}e^{i\varphi/b_0}$ and line element squared $b_0^2|z|^{2b_0-2}|dz|^2$ with $b_0>0$. The divisor sum follows from Gauss--Bonnet, and here the new tips are interior points with $b_0=2$. Thus \cite[(1.4), Theorem 1.2]{KokotovKorikov2026} applies with the Friedrichs condition. For each fixed component and for the connected sewn surface it gives

\begin{equation*}
Z(X)=\mathcal D(\Delta_X^\dagger)-\frac{\log 2-\gamma_{\rm E}}{2\pi}|X|,
\end{equation*}
where $\gamma_{\rm E}$ is Euler's constant. There is no separate vertex or cone-angle summand. Replacement can change the tip count, so this precise form matters. Subtracting yields

\begin{equation*}
\mathcal D(G_h)-\mathcal D(G)= Z(X_h)-\sum_v Z(X_v)
\end{equation*}
because the universal area terms cancel. Each use of this identity concerns a fixed surface before applying the uniform estimates.

For the finite-rank correction in (13), the factors are inverse images of piecewise constants. They are continuous locally off cuts and cones by elliptic regularity. For almost every fixed pole $y$ the kernel identity holds for almost every field point $x$. Subtract the common logarithm from the two singular columns in a regular disk about $y$. Both remainders are continuous there as functions of $x$, so their difference agrees with the finite-rank kernel at $x=y$. The products of $L^2$ factors are integrable on the diagonal and give exactly the ordinary finite-rank trace. On the model side $A_0-G=P$ has trace $n$, and the explicit model update has ordinary integrated diagonal since the finitely many Green columns are in $L^2$. This use of the regular diagonal is independent of the Hilbert--Schmidt error, whose trace need not exist.

Taking regular diagonals in (13) and using (7) gives the identity below. The global projection subtracted in (13) has trace one. The disjoint stabilized model adds $P$ of trace $n$. The correction in (13) pairs its projected columns $U_cX$ and the deviations $J$ separately.

\begin{equation*}
\begin{aligned}
Z(X_h)-\sum_v Z(X_v)
={}&(n-1)-\operatorname{tr}(B_c^*N^{-1}B_c)-\operatorname{tr}(WN^{-1}W^*)\\
&+\operatorname{tr}\big[X^2(I+X)^{-1}\big]
+\operatorname{tr}\big[J(I+X)^{-1}J^*\big]+O(h^\kappa).
\end{aligned}
\end{equation*}
Use $X^2(I+X)^{-1}=X-I+(I+X)^{-1}$ \emph{before} replacing $X$ by $S$. All changes now cost $O(h^\kappa)$. The scalar-dimension terms cancel. The two vertex inverse traces agree up to the power error, and the two occurrences of the flow correction involving $(I+S)^{-1}$ also cancel. This gives (B). Empty centered blocks are omitted for one sheet.

\subsection*{Replacement and ordered spectra}

The segment has capacity $\ell_e/4$ by \S3 and fits in the original hull. Thus $D_e,R,S,F,\mathrm C,W$ and both approximating expressions agree for the two geometries. Use (A) twice on the common space. The centered inverses are positive compact operators and their decreasing positive eigenvalues are precisely the ordered reciprocals. The min-max inequality bounds the discrepancy of every pair by the same operator norm error. Formula (B) separately compares the full finite parts. For two general equal-capacity configurations use the common upper hull bounds specified in \S1, just as after (11).

\subsection*{Location of the first cluster}

Use the radius $\rho$ fixed in Theorem 3. Let $Q_z=P+zI$ and $T_D(z)=(I-DQ_z)^{-1}D$ whenever defined. Subscript $D$ here denotes an operator. For $A$ and $A_0$ these are the resolvents $(\Delta_h-z)^{-1}$ and $(\Delta_0-z)^{-1}$ respectively, by the inverse identity. Since (7) implies $\|A-A_0\|=O(1/L)$, the inversions are uniformly bounded on $|z|=\rho$ by perturbation from $A_0$. This holds also for $\widehat A$. The Riesz projections $-\oint T_A(z)\,dz/(2\pi i)$ converge in norm to $P$, so have rank $n$. The same argument with any fixed smaller radius proves convergence to zero of all enclosed modes. There is precisely one true zero by connectivity.

The same argument applies to every allowed replacement using the old upper scales. This completes Theorem 1.

\section*{7. Separating the actual small modes}

Recall the notation of \S6. For bounded operators $D,E$ where the inverses exist we have

\begin{equation*}
T_D(z)-T_E(z)=(I-DQ_z)^{-1}(D-E)(I-Q_z E)^{-1}.
\end{equation*}
To compute the reduced quantity we use the resolvents on this fixed circle.

\subsection*{The integrated diagonal and a contour average}

On each fixed surface the difference $A-G_h$ is finite rank by (13), and its integrated diagonal equals its trace as shown in \S6. The same holds for $A_0-G=P$.

For $D=A,A_0,\widehat A$ set $\mathcal F_D=T_D-D=DQ_z(I-DQ_z)^{-1}D$. This product of two Hilbert--Schmidt factors with a bounded middle factor is trace class. On the circle the trace norm of $\mathcal F_A-\mathcal F_{\widehat A}$ is $O(h^\kappa)$ by (7), the inverse identity and the uniform Hilbert--Schmidt bounds on the stabilized models. Indeed, writing $\mathcal F_D=D\mathcal L_D D$ with $\mathcal L_D=Q_z(I-DQ_z)^{-1}$, the middle-factor difference costs $O(h^\kappa)$ in operator norm and either outer-factor difference costs this in Hilbert--Schmidt norm. For $D=A$ one has

\begin{equation*}
T_A-G_h=-\Pi/z+zG_h^2(I-zG_h)^{-1}
\end{equation*}
and similarly for $A_0$ with $P,G$. The positive-mode term contributes $-1/\lambda$ for each enclosed positive eigenvalue on integration against $dz/(2\pi iz)$, by its residue. The zero term integrates to zero. For each fixed surface summation is justified by the summable squared reciprocals and the circle avoiding the spectrum. Thus the reduced difference is exactly the contour average with this weight of

\begin{equation*}
\mathcal D(A)-\mathcal D(A_0)+\operatorname{tr}(\mathcal F_A-\mathcal F_{A_0}).
\end{equation*}
By (7) replace $A$ by $\widehat A$ with error $O(h^\kappa)$. The remaining diagonal difference integrates the explicit finite-rank kernel and so equals $\operatorname{tr}(\widehat A-A_0)$. Consequently the new integrand is $\operatorname{tr}(T_{\widehat A}-T_{A_0})$. This computation recovers the reduced comparison without estimating the enclosed reciprocals.

\subsection*{Edge determinant and expansion}

Put $K_z=(I-A_0 Q_z)^{-1}$. Since $A_0$ commutes with $Q_z$, finite-rank inversion gives

\begin{equation*}
T_{\widehat A}-T_{A_0}=-K_zY(N+Y^*Q_z K_zY)^{-1}Y^*K_z .
\end{equation*}
Indeed factor $I-\widehat A Q_z=I-A_0 Q_z+YN^{-1}Y^*Q_z$ and use the difference identity above. On sheet constants $K_z=-1/z$, on $H$ it is $(I-zG)^{-1}$. Thus the middle matrix before inversion is $\Phi(z)$, invertible by the lower bound on $R$ and bounded perturbation. Its derivative is $Y^*K_z^2Y$. Cyclicity gives (4). No branch of a logarithm across the enclosed small spectrum is needed.

Factor out $R^{1/2}$ on both sides. Write

\begin{equation*}
\mathcal C=R^{-1/2}BB^*R^{-1/2},\qquad \mathcal H(z)=R^{-1/2}W^*(I-zG)^{-1}WR^{-1/2},\qquad E(z)=-\mathcal C/z+z\mathcal H(z).
\end{equation*}
Use $\|\cdot\|_1$ for the trace norm. On a fixed annulus containing the circle within $0<|z|<1/\|G\|$, $\|E(z)\|=O(1/L)$ and $\|\mathcal H(z)\|_1=O(t)$ by the Hilbert--Schmidt product bound. Formula (4) takes minus the coefficient of $z$ in $\operatorname{tr}\log(I+E(z))$ via the convergent series. Pure powers of $-\mathcal C/z$ have no such coefficient. The first term gives $\operatorname{tr} \mathcal H(0)=t$. The quadratic term $-\operatorname{tr} E^2/2$ contributes $\operatorname{tr}(\mathcal C \mathcal H'(0))$. For each degree $k\ge3$ subtract the pure power before estimating. The telescoping identity for powers bounds the trace difference by $k O(t)(C_2/L)^{k-1}$ uniformly on the circle. Summing and extracting the coefficient gives (5), proving Theorem 3.

\section*{8. Checks, comparisons and limits}

\textbf{The tree and cycle tests.} On a tree the column constraints determine the edge flow. In the case of a single bridge (B) yields $\mu R$ with absolute error $O(h^\kappa)$. This holds even for a group with exponentially small capacity. The same conclusion for a segment with an $o(1)$ error is the limit in \cite[(1.10)]{KokotovKorikov2026}. For a loop the vertex block is empty on one sheet and the cycle correction accounts for the entire change. Reversing an orientation conjugates the edge matrices by the corresponding sign and changes the sign of the corresponding Green column. All scalar results are invariant.

\textbf{Two bridges with unrelated scales.} Join three sheets as a path $1\to2\to3$, set $a=a_1+a_2+a_3$, and use the incidence convention $+,-$ in traversal order. Write $x,y$ for the two ports on sheet 2. A centered forcing $f$ fixes the two currents at $a_1 f_1$ and $-a_3 f_3$. The Gram matrix of these two functionals restricted to $V_c$ has diagonal $a_i(a-a_i)/a$ for $i=1,3$, and mixed entry $a_1a_3/a$. Substitution into (B) gives

\begin{equation*}
Z(X_h)-\sum_{v=1}^3 Z(X_v)
=\frac{a_1(a-a_1)}a R_{11}+\frac{a_3(a-a_3)}a R_{22}
-\frac{2a_1a_3}{a}G(x,y)+O(h^\kappa).
\end{equation*}
Here the matrix $R$ includes the interactions. In particular $R_{12}=-G(x,y)$ on sheet 2. For fixed regular ports use the exponentially short pair of \S2 on the first edge and a single slit of length $h$ on the second. The first contribution is of order $h^{-2}$, the second of order $\log(1/h)$, and the mixed term can be a nonzero constant. The absolute error tends to zero, resolving all three scales in a single comparison.

\textbf{Two descriptions of a pair.} For two collinear cuts of length $u$ in matching positions on two sheets, with starting points separated by $d=u^\gamma$ on each sheet, one may alternatively use two separate edges with $\gamma<\alpha<1$. Orient both edges from the same sheet. Write $w$ for the limiting Green column difference, with fixed limiting regular points. Then $W_i\to w$ in $L^2$, and $R$ equals $\log(1/u)/\pi$ times the matrix with diagonal 1 and off-diagonal $\gamma$, up to bounded entries. The symmetric eigenvalue of that matrix gives $2\pi\|w\|^2/((1+\gamma)\log(1/u))$ for $t$ to leading order, just as in (3). The separate-edge bound degenerates as $\gamma\uparrow1$. The set calculation (3) remains uniform down to arbitrarily small gaps.

The two descriptions agree even at the level of the bounded constant. With the two fixed starting ports, set $m_\Sigma=m_++m_-$. Then

\begin{equation*}
R_{11}=\frac{\log(4/u)}{\pi}+m_\Sigma,\quad
R_{22}=R_{11}+O(d),\quad
R_{12}=\frac{\log(1/d)}{\pi}+m_\Sigma+O(d).
\end{equation*}
The compression to the symmetric unit vector is $2R_{\rm group}+O(d)$ with $R_{\rm group}=\log(2/\sqrt{du})/\pi+m_\Sigma$. In the symmetric and antisymmetric basis the mixed entry is $O(d)$, while the antisymmetric diagonal grows like $(1-\gamma)\log(1/u)/\pi$. The divergence fixes the symmetric flow at $1/\sqrt 2$ for unit total current. Minimizing over the remaining circulation therefore gives resistance $R_{\rm group}+O(d)$, so the two vertex traces agree through the constant. For the full finite part the extra cycle also carries the difference column $(W_1-W_2)/\sqrt 2$. Its norm is $O(d\sqrt{1+|\log d|})$ by scaling the two local log terms on radius $2d$ and integrating $O(d/r)$ farther out. Thus the cycle trace in this example is $O_\gamma(d^2)$.

\textbf{One separating slit.} For a segment at fixed ports the unique disappearing reciprocal equals the full change less the reduced change. The tree formula and (5) therefore give, with $R=D_e+m_++m_-$,

\begin{equation*}
\lambda_1^{-1}=\mu R+I_e/R+
\langle W_e,GW_e\rangle/(\mu R^2)+O(L^{-3}).
\end{equation*}
The first term recovers the log and Robin terms of \cite[(1.11)]{KokotovKorikov2026}. The sign of the next coefficient is fixed by the cancellation with the $-I_e/R$ term in the reduced law. This derivation uses neither a root location argument nor inversion of a shifted eigenvalue estimate.

\textbf{Limits of the estimate.} The proof uses matching, collinear copies for a whole group. With unrelated arrangements across the two disks the odd harmonic function in \S3 need not satisfy transmission. The exponent deteriorates as separate groups approach the hull scale. The integrated bound also uses a fixed tip count. These are concrete constraints on the replacement argument. The arguments identify no optimal power. They also leave open whether translating the comparison segment to align the first moments improves the error.

\section*{Contributions, AI use and review status}

Michael Haislip is the project initiator and coordinator. His role included supplying the source article, setting the direction and constraints of the work, requesting the referee review and the stronger theorem of this version, and authorizing resources. These are project-level contributions and do not imply independent verification of the proofs. He claims no mathematical authorship of them.

OpenAI Codex and Anthropic Claude made substantial contributions to this work, which is AI-generated research and not only AI-assisted editing. Codex led the derivations, the literature searches and the writing of the successive manuscripts. Claude acted as a separate reviewer of the earlier version and of this one, reconstructed the main arguments by hand, proposed corrections and supplied the scale-sensitive norm estimate used after (12). Claude also prepared this edition, including the figure, the bibliography check and this statement. Exact model versions are given only where records support them: the edition was prepared with Claude Opus 5.6, and the versions used earlier are not asserted. The AI systems are disclosed as tools and are not listed as authors.

The results rest on the conventional proof given here. Checking consisted of hand reconstruction by the AI systems, including supporting agents used on earlier versions. No independent human mathematical peer review has taken place, no part has been formalized in a proof assistant, and no numerical experiment supports the estimates. The literature searches were limited to public texts and metadata. They found no statement that includes the joint estimates of Theorems 1 and 2, but they were not exhaustive and do not establish priority.

\section*{Data availability}

No data sets were generated or analyzed. The \LaTeX\ source is sufficient to reproduce this document.


\begin{thebibliography}{99}\small\setlength{\itemsep}{0pt}\setlength{\parskip}{1pt}
\bibitem{KokotovKorikov2026} A. Yu. Kokotov and D. V. Korikov, Regularized $\zeta_\Delta(1)$ for polyhedra, SIGMA 22 (2026), 018, 31 pages. \href{https://doi.org/10.3842/SIGMA.2026.018}{doi:10.3842/SIGMA.2026.018}, \href{https://arxiv.org/abs/2502.03351}{arXiv:2502.03351}.
\bibitem{Burger1990} M. Burger, Small eigenvalues of Riemann surfaces and graphs, Math. Z. 205 (1990), 395--420. \href{https://doi.org/10.1007/BF02571252}{doi:10.1007/BF02571252}. \href{https://people.math.ethz.ch/~burger/pub/1990_Small_eigenvalues.pdf}{Author copy}.
\bibitem{BonnaillieNoelDambrineLacave2016} V. Bonnaillie-No\"el, M. Dambrine and C. Lacave, Interactions between moderately close inclusions for the two-dimensional Dirichlet--Laplacian, Appl. Math. Res. Express 2016 (2016), no. 1, 1--23. \href{https://doi.org/10.1093/amrx/abv008}{doi:10.1093/amrx/abv008}, \href{https://arxiv.org/abs/1502.07070}{arXiv:1502.07070}.
\bibitem{AbatangeloFelliHillairetLena2019} L. Abatangelo, V. Felli, L. Hillairet and C. L\'ena, Spectral stability under removal of small capacity sets and applications to Aharonov--Bohm operators, J. Spectr. Theory 9 (2019), no. 2, 379--427. \href{https://doi.org/10.4171/JST/251}{doi:10.4171/JST/251}, \href{https://arxiv.org/abs/1611.06750}{arXiv:1611.06750}.
\bibitem{FelliNorisOgnibeneSiclari2025} V. Felli, B. Noris, R. Ognibene and G. Siclari, Quantitative spectral stability for Aharonov--Bohm operators with many coalescing poles, J. Eur. Math. Soc. (2025), online first. \href{https://doi.org/10.4171/JEMS/1632}{doi:10.4171/JEMS/1632}, \href{https://arxiv.org/abs/2306.05008}{arXiv:2306.05008}.
\bibitem{AissiouHillairetKokotov2012} T. Aissiou, L. Hillairet and A. Kokotov, Determinants of pseudo-Laplacians, Math. Res. Lett. 19 (2012), no. 6, 1297--1308. \href{https://doi.org/10.4310/MRL.2012.v19.n6.a10}{doi:10.4310/MRL.2012.v19.n6.a10}, \href{https://arxiv.org/abs/1202.4027}{arXiv:1202.4027}.
\bibitem{WardHenshawKeller1993} M. J. Ward, W. D. Henshaw and J. B. Keller, Summing logarithmic expansions for singularly perturbed eigenvalue problems, SIAM J. Appl. Math. 53 (1993), no. 3, 799--828. \href{https://doi.org/10.1137/0153039}{doi:10.1137/0153039}. \href{https://personal.math.ubc.ca/~ward/papers/strong_sum.pdf}{Author copy}.
\bibitem{PaquinLefebvreIyaniwuraWard2022} F. Paquin-Lefebvre, S. Iyaniwura and M. J. Ward, Asymptotics of the principal eigenvalue of the Laplacian in 2D periodic domains with small traps, European J. Appl. Math. 33 (2022), no. 4, 646--673. \href{https://doi.org/10.1017/S0956792521000164}{doi:10.1017/S0956792521000164}. \href{https://www.bio.ens.psl.eu/~paquin/eig_revise.pdf}{Author copy}.
\bibitem{IyaniwuraWard2021} S. Iyaniwura and M. J. Ward, Asymptotic analysis for the mean first passage time in finite or spatially periodic 2D domains with a cluster of small traps, ANZIAM J. 63 (2021), 1--22. \href{https://doi.org/10.21914/anziamj.v63.15976}{doi:10.21914/anziamj.v63.15976}.
\bibitem{MazyaMovchan2007} V. Maz'ya and A. Movchan, Uniform asymptotic formulae for Green's functions in singularly perturbed domains, J. Comput. Appl. Math. 208 (2007), no. 1, 194--206. \href{https://doi.org/10.1016/j.cam.2006.10.038}{doi:10.1016/j.cam.2006.10.038}, \href{https://arxiv.org/abs/math/0601707}{arXiv:math/0601707}.
\bibitem{TrifanovaBagmutovKatasonovPopov2023} E. S. Trifanova, A. S. Bagmutov, V. G. Katasonov and I. Yu. Popov, Asymptotic expansions of resonances for waveguides coupled through converging windows, Chelyabinsk Phys. Math. J. 8 (2023), no. 1, 72--82. \href{https://www.mathnet.ru/eng/chfmj311}{Math-Net.Ru:chfmj311}. Journal-assigned DOI 10.47475/2500-0101-2023-18106.
\bibitem{ChristiansenDatchev2023} T. J. Christiansen and K. Datchev, Low energy scattering asymptotics for planar obstacles, Pure Appl. Anal. 5 (2023), no. 3, 767--794. \href{https://doi.org/10.2140/paa.2023.5.767}{doi:10.2140/paa.2023.5.767}, \href{https://arxiv.org/abs/2210.05744}{arXiv:2210.05744}.
\bibitem{ChristiansenDatchevYang2025} T. J. Christiansen, K. Datchev and M. Yang, Low energy resolvent asymptotics of the multipole Aharonov--Bohm Hamiltonian, SIAM J. Math. Anal. 57 (2025), no. 6, 6282--6299. \href{https://doi.org/10.1137/24M1712473}{doi:10.1137/24M1712473}, \href{https://arxiv.org/abs/2408.03233}{arXiv:2408.03233}.
\end{thebibliography}
\end{document}